\documentclass[11pt]{article}
\usepackage[a4paper,left=29mm,right=29mm,top=26mm,bottom=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{lmodern,microtype,booktabs,enumitem}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Weakly cross-intersecting set pairs on nearly minimal ground sets},
  pdfauthor={Youcheng Wang},pdfsubject={Extremal set theory},
  pdfkeywords={Weak cross-intersection, set pairs, interval packing, Boolean lattice, deletion codes}}
\setlist{leftmargin=1.8em,itemsep=3pt,topsep=4pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Ph}{\mathbb Q}
\newcommand{\e}{\mathrm e}
\newcommand{\bin}{\operatorname{Bin}}
\newcommand{\id}{\mathbf 1}
\newcommand{\bnd}{\mathsf U}
\newcommand{\blank}{\square}
\newcommand{\smalltitle}[1]{\par\smallskip\noindent\textbf{#1}\quad}
\newenvironment{localtable}[2]{%
  \begin{center}\begin{minipage}{\linewidth}\centering
  \refstepcounter{table}\label{#1}\textbf{Table \thetable.} #2\par\smallskip
}{\par\end{minipage}\end{center}}
\begin{document}

\begin{center}
{\LARGE\bfseries Weakly cross-intersecting set pairs\\[4pt]
on nearly minimal ground sets\par}
\medskip
{\large Youcheng Wang\par}
\end{center}
\begin{abstract}
Let $g(r,t)$ be the largest number of pairs $(A_i,B_i)$ of disjoint
sets of sizes $r,t$ such that $A_i\cap B_j$ or $A_j\cap B_i$ is
nonempty whenever $i\ne j$. Write $T=r+t$ and $U=T^T/(r^r t^t)$.
For all sufficiently large $r$ and all $t\ge r$, we construct a
family of size at least $U\exp\{-C(\log\log r)^2\}$ on
$T+O(T/(\log r)^4)$ points, with absolute constants. Consequently
$g(r,t)/\binom Tr=r^{1/2+o(1)}$ uniformly in $t\ge r$.
The construction leaves one block free at each of several scales.
A colouring detects the exchange of a free block even when many
blocks have the same count. Given a subset as a bit array, a
deterministic algorithm finds a pair with $A_i$ inside the subset
and $B_i$ outside it, or reports failure, in $O(T)$ word operations.
For every $1\le r\le t$, a two-stage sampling argument gives
$g(r,t)\le U\exp\{-1/(100r)\}$ on arbitrary finite ground sets.
Whether $g(r,r)=o(4^r)$ remains open.
We also prove $2g(2,t)<3.4396(t+2)^2$ for every positive integer $t$
and give an application to exact binary reconstruction.
\end{abstract}

\noindent\textbf{Keywords.} Weak cross-intersection, set pairs, interval packing,
Boolean lattice, deletion codes.

\section{Introduction}\label{sec:start}

A family of ordered pairs $(A_i,B_i)$ of subsets of a finite set $X$
is \emph{weakly cross-intersecting} if $A_i\cap B_i=\varnothing$
for every $i$ and
\[
          A_i\cap B_j\ne\varnothing
       \quad\text{or}\quad A_j\cap B_i\ne\varnothing
       \qquad (i\ne j).
\]
For positive integers $r,t$, let $g(r,t)$ be the maximum size of
such a family with $|A_i|=r$ and $|B_i|=t$, allowing any finite $X$.
This problem goes back to Tuza~\cite{tuza} and was studied by
Kir\'aly, Nagy, P\'alv\"olgyi and Visontai~\cite{knpv}.
Interchanging the two sets allows us to assume $r\le t$. Put
\[
 T=r+t,\qquad p=r/T,\qquad q=t/T,\qquad
 \bnd=\bnd(r,t)=p^{-r}q^{-t}.
\]
All logarithms are natural unless the base is indicated.

A pair $(A,B)$ is a partial binary word with ones on $A$, zeros on
$B$ and free coordinates elsewhere. Its completions form the interval
\[
          [A,X\setminus B]=\{S\subseteq X:A\subseteq S,\ S\cap B=\varnothing\}.
\]
Two words have a common completion precisely when both cross-intersections
are empty. Indeed, the union of their positive sets then works.
We call a family with disjoint completion intervals a \emph{packing}.
Write $\nu_{H;r,H-t}$ for its maximum size at fixed $|X|=H\ge T$.
This is the interval packing problem on levels $r$ through $H-t$
of the Boolean lattice~\cite{engel,dong}.

On the minimum ground set of size $T$, the intervals are singletons,
so $\nu_{T;r,r}=\binom Tr$. The same bound holds on any ground set
if both directions must meet~\cite{bollobas}, or if the pairs can
be ordered so that $B_i\cap A_j\ne\varnothing$ for $i<j$~\cite{frankl}.
Under independent membership with probability $p$, each completion
interval has mass $p^rq^t=1/\bnd$. The all-zero word lies in none
of them, giving the classical strict bound
$g(r,t)<\bnd$ of Tuza~\cite{tuza}, as stated and proved
in~\cite[Theorem 13]{knpv}. The possible cardinalities
form a bounded set of integers, so the maximum exists.

\subsection{Main result}

\begin{theorem}\label{thm:main}
There are absolute constants $C>0$ and $r_0$ such that for all
integers $t\ge r\ge r_0$ there is a ground set of size
$H_*=T+O(T/(\log r)^4)$ on which
\[
     \nu_{H_*;r,H_*-t}\ \ge\
     \bnd\,\exp\{-C(\log\log r)^2\}.
\]
The packing is explicit. Given a complete bit array on this ground set,
one can find its covering pair or certify that none exists in deterministic
$O(T)$ time and linear space in the word model of Section~\ref{sec:algo}.

For all integers $1\le r\le t$, independently of the ground set,
\[
                     g(r,t)\le \bnd\,\exp\{-1/(100r)\}.
\]
\end{theorem}

Stirling's formula gives, uniformly for $t\ge r$,
\begin{equation}\label{eq:atom}
 \frac{\binom Tr}{\bnd}
 =\Pp\{\bin(T,p)=r\}=\frac{1+O(1/r)}{\sqrt{2\pi r q}} .
\end{equation}
Consequently, as $r\to\infty$,
\[
       \frac{g(r,t)}{\binom Tr}=r^{1/2+o(1)}
       \qquad\text{uniformly for }t\ge r.
\]
The same estimate holds with $g(r,t)$ replaced by
$\nu_{H_*;r,H_*-t}$. In particular there is no fixed $\eta>0$
for which $g(r,r)=O(4^r/r^\eta)$.

\subsection{Two questions and the role of the ground set}

Kir\'aly et al.~\cite[Theorems 11 and 20]{knpv} proved the lower bound
$(2-o(1))\binom Tr$ as $T\to\infty$ and determined $g(2,2)=10$.
Their Problem~2 asks whether $g(r,t)<2\binom Tr$ always holds.
Wagner~\cite[Section 3.2 and Appendix A]{wagner} disproved this with
$146$ pairs of type $(4,4)$, exceeding $2\binom84=140$.
Problem~3 of~\cite{knpv}, repeated as Problem~3.3
of~\cite{wagner}, asks whether $g(r,r)/4^r$ tends to zero.
Theorem~\ref{thm:main} leaves this open. Its upper bound quantifies
the strict product bound by a relative gap independent of $H$.

For comparison, put $d=H-T$. The exact result for short intervals is
\begin{equation}\label{eq:short}
     \nu_{H;r,H-t}=\binom Hr
     \qquad\text{if}\qquad 0\le d\le\lfloor t/r\rfloor .
\end{equation}
The upper bound counts lower endpoints. The condition is equivalent
to $H\ge(r+1)d+r$, as in Dong and Mao~\cite[Theorem 1.2]{dong}.
Their note after the abstract in version~2 traces this packing to
earlier work on Stanley depth. At equality $H=(r+1)d+r$, take
the set size $r$ and the parameter $c=d+1$ in Keller, Shen, Streib
and Young~\cite[Lemmas 3.1 and 3.2]{kssy}. For $1\le d\le
\lfloor(H-r)/(r+1)\rfloor$, use the construction of Ge, Lin and
Shen~\cite[Section 3, Proposition 3.3]{gls} with their lower rank
equal to $r$, their offset $\ell=0$ and their increment $s=d$.
The case $d=0$ is immediate.

Let $H_0=T+\lfloor t/r\rfloor$. Leaving further coordinates free
gives $\nu_{H;r,H-t}\ge\binom{H_0}r$ for $H\ge H_0$
\cite[Corollary 4.1]{dong}. The guaranteed gain satisfies
\[
 \frac{\binom{H_0}r}{\binom Tr}
 =\prod_{j=0}^{r-1}\left(1+\frac{\lfloor t/r\rfloor}{T-j}\right)
 \le (1+1/r)^r\le\e .
\]
The packing of Theorem~\ref{thm:main} uses more free coordinates
than this range permits, while still using $H_*=(1+o(1))T$.
We do not determine the optimum at each $H$.

\subsection{Outline of the construction}

Partition some coordinates into equal blocks and leave one block
blank. If two partial words have a common completion and their blanks
differ, the two blocks exchanged with the blank must contain the same
number of ones. When all prescribed block counts are distinct,
permutation parity detects the exchange. Section~\ref{sec:one}
already gives an unbounded gain this way.

Two changes bring the exponent up to $1/2$. A checksum for repeated
symbols allows many blocks to share a count (Section~\ref{sec:swap}).
We then use several layers of decreasing block sizes, leaving one
blank in each layer (Section~\ref{sec:lower}). At the first layer
where the blanks differ, later layers can offset only a small
difference of counts. Coarse bins and one additional parity bit
reduce the comparison to an exchange of equal symbols.
Section~\ref{sec:algo} uses the bits at always prescribed coordinates
to select a colour and gives the locator.

Section~\ref{sec:upper} proves the upper bound independently.
Section~\ref{sec:small} treats the limit with one side fixed and
gives finite bounds certified in Appendix~\ref{app:cert}.
Section~\ref{sec:compression} applies the packing to a joint
extremal probability in binary reconstruction.

\section{The one-blank construction}\label{sec:one}

\begin{proposition}\label{prop:plain}
Let $N\ge2$ and $b\ge1$ be integers with $Nb\le T$, and use the convention that invalid
binomial coefficients are zero. Then
\[
 \frac{g(r,t)}{\binom Tr}\ge
 \frac{N+1}{2}\left(1-\binom N2
       \frac{\sum_{j=0}^b\binom bj^2\binom{T-2b}{r-2j}}{\binom Tr}
        \right)_+ .
\]
In particular, $g(r,r)=\Omega(r^{1/5}\binom{2r}r)$.
\end{proposition}

\begin{proof}
Use $N+1$ blocks of size $b$ and a core of size $T-Nb$.
Leave one block blank. Specify all the other coordinates, using
$r$ ones. Each choice of blank gives $\binom Tr$ words. Keep only
the words with distinct counts of ones among the $N$ fixed blocks.
For any two such blocks, equality has probability equal to the
fraction in the display, by counting the common count $j$ in a
uniform $r$-subset of the $T$ fixed positions. Apply the union bound.

Order the blank before all counts and keep words whose resulting
list is an even permutation of its sorted form. Interchanging the
first two whole blocks, including a possible blank, pairs even
and odd lists over the union of all choices of blank.
Consider two kept words with a common
completion. If their blanks differ, all other blocks and the core
agree. Their one-counts total $r$ in both words. Thus the exchanged
symbol is the same on the two sides, and the lists differ by a single
transposition. This contradicts parity. If the blank is the same,
the two words coincide.

For $T=2r$, take $N=\lfloor c r^{1/5}\rfloor$ and
$b=\lfloor 2r/N\rfloor$. With independent fair bits, the probability
that two block counts agree is $\binom{2b}b4^{-b}=O(b^{-1/2})$.
Given these blocks, the maximum probability that the remaining bits
complete the sum to $r$ is $O((T-2b)^{-1/2})$. Dividing by the
unconditional probability $\Theta(T^{-1/2})$ preserves the
$O(b^{-1/2})$ estimate since $T-2b\sim T$. Thus the union
bound costs $O(N^2/\sqrt b)=O(c^{5/2})$. Choose $c>0$
sufficiently small.
\end{proof}

For example, $N=6$ and $b=1000$ give a factor greater than $2.5635$
at $r=t=3000$. The factor is greater than $4.0041$ for
$N=16$, $b=16384$, $r=t=131072$. Both are lower bounds obtained by
integer arithmetic. No large table of words is required.

\section{Colouring an exchange with the blank}\label{sec:swap}

A list of length $n\ge2$ contains a single blank $\blank$ and
$n-1$ symbols from an ordered alphabet. A move exchanges the blank
with a nonblank entry, at any distance. The blank is the smallest
symbol. Let $D\ge1$ be an integer. Each other symbol may occur at
most $D$ times.

\begin{lemma}[Blank exchange]\label{lem:blank}
The graph with these lists as vertices and the moves as edges has a
proper colouring with at most $2D\lceil\log_2 n\rceil$ colours. Given
a list, its colour can be computed in $O(n\log n)$ word operations
when symbols, indices and the modulus fit in a bounded number of
words and comparisons take constant time.
\end{lemma}

\subsection{An example and the bit positions}

Parity alone can fail. For example, $\blank aa$ and $aa\blank$
both have even inversion count. The extra information will be a
checksum of the positions of repeated symbols.

Number positions from $0$ to $n-1$. For $u\ne v$, let $\ell(u,v)$
be the position of the most significant differing bit, numbering
bits from zero at the least significant end. Put $L=\lceil\log_2 n\rceil$.
If $u<v<w$, then
\[
 \ell(u,v)\ne\ell(v,w),\qquad
 \ell(u,w)=\max\{\ell(u,v),\ell(v,w)\}.
\]
Indeed, the highest differing bit rises from zero to one in each
ordered comparison, so it cannot be the same foremost difference
twice in a row.

For a nonblank symbol $a$ with positions $p_1<\cdots<p_d$, form
\[
             G_a=(\ell(p_1,p_2),\ldots,\ell(p_{d-1},p_d)).
\]
Removing one position from a list of at least two positions deletes
one entry from $G_a$. At an interior position the larger of two
adjacent entries survives. Deleting an endpoint removes the
single gap incident to it.

Suppose a copy of $a$ moves right past at least one other copy.
Let $p_k=u$ be its old position and $p_{k+1}=v$ the next occurrence.
In the new position list the entries of ranks $k,k+1$ are $v,w$
with $w>v$. If just one copy was passed, $w$ is the destination.
If several were passed, $w$ is the old $p_{k+2}$. In either case
the $k$th gap changes from $\ell(u,v)$ to $\ell(v,w)$, and these
values differ. A move to the left follows by interchanging the
old and new lists. Deleting the moved copy from each position
list leaves identical lists, so the distinct gap words share
a one-deletion subsequence.

For example, $aaa\blank\to a\blank aa$ changes the position list
from $(0,1,2)$ to $(0,2,3)$ and the gap word from $(0,1)$ to
$(1,0)$. The argument uses $k=2$ even though the preceding gap
also changes.

\subsection{Checksums and the proof of Lemma~\ref{lem:blank}}

For an integer word $z$ of length $m=d-1$ over $\{0,\ldots,L-1\}$,
put
\[
 S(z)=\sum_{i=1}^m z_i\bmod L,\qquad
 R(z)=\sum_{i=1}^{m-1}i\,\id\{z_i\le z_{i+1}\}\bmod D .
\]
Empty sums vanish. These are the symbol and comparison checksums
of the nonbinary single-deletion code of Tenengolts~\cite{ten,avr},
with one modification. We use the common modulus $D$ for the
comparison checksum across different word lengths. The next proof
explains why this works.

\begin{lemma}\label{lem:vt}
Suppose $1\le m<D$. Two words of length $m$ with identical
checksums and a common subsequence of length $m-1$ are equal.
\end{lemma}

\begin{proof}
The first checksum identifies the deleted symbol. For $m=1$ this
suffices. For $m\ge2$, each word has a binary comparison list
$\id\{z_i\le z_{i+1}\}$ of length $h=m-1$. Deleting an interior
symbol merges two comparisons into one. If they were the same, the
new comparison has that value by transitivity. If they differed,
one of them survives. Hence the two binary lists also share a
one-deletion subsequence.

Write the lists as insertions of bits $u,v$ into their common
subsequence $(b_s)$ at positions $i\le j$, respectively, starting
at one. The difference of the weighted sums is
\[
                             jv-iu-\sum_{s=i}^{j-1}b_s .
\]
Its absolute value is at most $h<D$, so equality modulo $D$ gives
zero. For different inserted bits the expression cannot be zero.
For equal bits, all intervening bits must equal the inserted bit,
and the binary lists agree.

The two original words now have the same comparison list and differ
at most by moving a value $a$ past a segment $x_1,\ldots,x_l$.
All cyclic comparisons of $a,x_1,\ldots,x_l,a$ must agree. A strictly
decreasing cycle is impossible, and a nondecreasing one is constant.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:blank}]
Take inversion parity of the list, together with the sums of
$S(G_a)$ and $R(G_a)$ over nonblank symbols, in the two indicated
residue groups. If no equal copy is passed, stable ranks of equal
symbols are unchanged. Exchanging a blank and a symbol then changes
permutation parity. This includes the case $n=2$.
Otherwise the moved symbol has two distinct gap words with a common
one-deletion subsequence. By Lemma~\ref{lem:vt}, at least one of
its checksums changes. The other position lists
are identical, so this change survives addition. Stable sorting
and the permutation cycle count compute parity. One linear scan of
the grouped positions computes the remaining values.
\end{proof}

\begin{localtable}{tab:swap}{An exchange with unchanged inversion parity.}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lclcc@{}}
\toprule
List & Positions of $a$ & $G_a$ & Parity & $S(G_a)$\\
\midrule
$\blank\,a\,a\,b$ & $1,2$ & $(1)$ & 0 & 1\\
$a\,a\,\blank\,b$ & $0,1$ & $(0)$ & 0 & 0\\
\bottomrule
\end{tabular}
\end{localtable}
In Table~\ref{tab:swap}, $n=4$ and $L=2$. The two $a$ entries are indistinguishable,
and the position checksum detects the exchange missed by parity.

\section{A packing with several block sizes}\label{sec:lower}

A layout has layers numbered $1,\ldots,h$. Take positive integers
$N_i,b_i,D$ with $\sum_iN_ib_i\le T$. At layer $i$ use $N_i+1$
disjoint blocks of length $b_i$, exactly one of which is left blank.
Different layers are disjoint. The core consists of $T-\sum_i N_i b_i$
further coordinates and is always specified. Thus the ground-set size
is $H=T+\sum_i b_i$. Exactly $T$ bits are prescribed in every word.
Of these, exactly $r$ must be ones.

Choose an integer interval $[l_i,u_i]\subseteq[0,b_i]$ for the
one-count of each nonblank block, and an integer width $w_i$ satisfying
\begin{equation}\label{eq:sep}
                   w_i>\sum_{j>i}(u_j-l_j).
\end{equation}
A block with count $s$ receives the symbol $\lfloor s/w_i\rfloor$.
A word is admissible if every nonblank block satisfies its count
restriction and no nonblank symbol occurs more than $D$ times in
any one layer. Its colour at layer $i$ consists of the colour in
Lemma~\ref{lem:blank} and the parity of the sum of the nonblank
symbols. Use the vector of layer colours as the overall colour.
There are at most
\[
                           \prod_{i=1}^h \bigl(4D\lceil\log_2(N_i+1)\rceil\bigr)
\]
colours.

\begin{lemma}\label{lem:collision}
Admissible words of the same colour form a packing.
\end{lemma}
\begin{proof}
Fix a common completion. Let $s_{jk}$ be its one-count in block
$k$ of layer $j$, and let $a_j,a'_j$ be the two choices of blank.
Subtracting the two prescribed totals in that layer leaves exactly
\[
             \Delta_j=s_{j a'_j}-s_{j a_j}.
\]
For equal blanks this is zero, regardless of the omitted count.
Otherwise each of the two blocks is prescribed in the other word,
so $|\Delta_j|\le u_j-l_j$. All core bits agree, and both words
prescribe $r$ ones. Thus $\sum_j\Delta_j=0$.

If the blanks differ, let $i$ be the first layer in which they do.
Even if later changes cancel the difference exactly, we have
\[
 |\Delta_i|=\left|\sum_{j>i}\Delta_j\right|
 \le\sum_{j>i}(u_j-l_j)<w_i.
\]
The two exchanged counts therefore lie in the same or adjacent
bins. All other symbols in layer $i$ agree, so equality of the
sum parities rules out adjacent bins. The two symbol lists now
differ by one exchange with the blank, contradicting
Lemma~\ref{lem:blank}. If all blanks agree, the words coincide.
\end{proof}

\smalltitle{Why include the sum parity?}
Consider two layers of three blocks each, of lengths $3$ and $2$,
with all counts allowed, widths $3,1$ and cap $D=2$. Number blocks
from zero. For a completion with count lists $(1,0,3)$ and $(0,1,2)$,
the blank vectors $(0,2)$ and $(2,0)$ give prescribed layer totals
$(3,1)$ and $(1,3)$. Both words have type $(4,6)$ with no core.
Their three exchange fields are all zero in both layers. The symbol
sums in the second layer are both odd. Only the first layer's sum
parity separates the words.

\subsection{The scales}

For the remainder of the lower bound take $r$ sufficiently large.
We give integer choices to make the layout reproducible. Set
\[
 s=\lceil\log_2 r\rceil,\qquad P_i=s^{2^i},\qquad
 h=\max\{i\ge1:P_i^2<r\},\qquad L_i=\sqrt r/P_i,\quad L_{h+1}=1 ,
\]
where the formula for $L_i$ applies for $1\le i\le h$ only.
We have $h=O(\log\log r)$ and $L_1>\cdots>L_h>1$. Define
\[
  N_i=\big\lceil L_i/L_{i+1}\big\rceil,\quad
  b_i=\big\lceil T/P_i^2\big\rceil,\quad
  R_i=100s\lceil L_i\rceil,\quad D=s^3 .
\]
Let $[l_i,u_i]$ be the integers in
$[pb_i-R_i,pb_i+R_i]\cap[0,b_i]$ and put
$w_i=1+\sum_{j>i}(u_j-l_j)$.
For sufficiently large $r$, $s^4<r$, so there is at least one layer.
For $i<h$ we have $N_i=P_i$. Maximality of $h$ gives
\[
 P_h^2<r\le P_h^4,\qquad 1<L_h\le P_h,\qquad
 N_h=\lceil L_h\rceil
 =1+\left\lfloor\frac{\lfloor\sqrt{r-1}\rfloor}{P_h}\right\rfloor .
\]
Thus $N_h=P_h$ at $r=P_h^4$, with no further layer, and $N_h=2$
when $1<L_h\le2$. Always $w_h=1$. Every count interval is nonempty
and clipping at the endpoints can only reduce its span.
Write $H_*$ for the size of this specific layout, so that
\begin{equation}\label{eq:ground}
              H_*=T+\sum_{i=1}^h\left\lceil T/P_i^2\right\rceil .
\end{equation}
Since $N_i\le 2P_i$ and $L_i^2\le pb_i<L_i^2+p\le2L_i^2$,
summing the rapidly decreasing powers of $1/s$ gives
\begin{align}
       p\sum_i N_i b_i
        &\le 4r\sum_i P_i^{-1}\le 8r/s^2 <r, \label{eq:budget}\\
       \frac{H_*-T}{T}&\le 2\sum_iP_i^{-2}\le 4/s^4, \label{eq:overhead}\\
       \prod_{i=1}^h (N_i+1)&\ge L_1/L_{h+1}=\sqrt r/s^2 .\label{eq:gain}
\end{align}
In particular, the core has length at least $(1-8/s^2)T$.
On the other hand $H_*-T\ge b_1\ge T/s^4>t/r$ for sufficiently
large $r$, beyond the range of~\eqref{eq:short}.

\subsection{Most prescribed words are admissible}

\begin{lemma}\label{lem:good}
For each choice of blanks, a uniform $r$-subset of the $T$ prescribed
positions is admissible with probability $1-o(1)$, uniformly for
$t\ge r$.
\end{lemma}
\begin{proof}
First use independent membership of probability $p$. The block counts
are independent with means $\mu_i=pb_i$ at layer $i$. The Bernstein
inequality for a sum $Y$ of independent indicators gives
\[
 \Pp(|Y-\mu_i|>R_i)
    \le 2\exp\left\{-\frac{R_i^2}{2(\mu_i+R_i/3)}\right\}
    \le 2r^{-20}
\]
for all sufficiently large $r$. Indeed,
\[
 \frac{R_i^2}{2(\mu_i+R_i/3)}\ge
 \min\{R_i^2/(4\mu_i),3R_i/4\}\ge\min\{1250s^2,75s\},
\]
even when $L_h$ is close to one. There are at most $r$ nonblank blocks,
since each has mean at least one.

A binomial variable with $b$ trials has largest point probability
at most $C_0/\sqrt{bpq}$ for an absolute $C_0$. Indeed, use Fourier
inversion and
\[
      |q+p\e^{iz}|^b\le\exp\{-2bpq\sin^2(z/2)\}
\]
on $[-\pi,\pi]$, using $\sin(|z|/2)\ge |z|/\pi$ and integrating
the resulting Gaussian bound. As $q\ge1/2$ and a bin contains at
most $w_i$ integers, each symbol has probability
at most $C_1 w_i/L_i$. The mean number of its occurrences in that
layer is at most $C_2 hs$ because
\[
                w_i\le 1+400hsL_{i+1},\qquad
                N_i\le 2L_i/L_{i+1}.
\]
Condition on the symbol of one specified nonblank block. Among the
other nonblank blocks in the layer its multiplicity is binomial.
The chance that $D$ or more of them share that symbol is at most
$(\e C_2 hs/D)^D=o(r^{-20})$. If any symbol has multiplicity greater
than $D$, one of the actual blocks witnesses this event. A union
bound over the blocks avoids any factor depending on the size of
the symbol alphabet.

The total failure probability is $O(r^{-19})$ in the product law.
Conditioning on exactly $r$ ones costs a factor $O(\sqrt r)$
by~\eqref{eq:atom}, uniformly for $t\ge r$. This gives the required
uniform distribution and failure probability $o(1)$.
\end{proof}

There are exactly $\binom Tr\prod_i(N_i+1)$ partial words before
the restrictions. The unspecified coordinates recover the blank
vector because every block is nonempty. We can count admissible
words separately for each such vector and add. Choosing a largest
colour class and applying Lemmas~\ref{lem:collision} and~\ref{lem:good}
gives a packing of size at least
\begin{equation}\label{eq:packing}
       (1-o(1))\binom Tr
          \prod_{i=1}^h\frac{N_i+1}{4D\lceil\log_2(N_i+1)\rceil}.
\end{equation}
Each denominator in~\eqref{eq:packing} is $O(s^4)$.
Together, \eqref{eq:atom} and~\eqref{eq:gain} contribute at least
a constant times $s^{-2}$ after division by $\bnd$.
The total logarithmic loss is therefore at most
$2\log s+O(h\log s)=O((\log\log r)^2)$, uniformly in $t\ge r$.
The next section removes the need to find a largest colour class.

\section{An explicit rule and a linear-time locator}\label{sec:algo}

\subsection{Choosing a colour from the core}

All words with a common completion have identical core strings.
We may therefore select a colour as a function of that string.
Put $\lambda_i=\lceil\log_2(N_i+1)\rceil$. In order, the four
fields are inversion parity, the two summed checksums and the parity
of the symbol sum. Their widths are
\[
        1,\quad \lceil\log_2\lambda_i\rceil,\quad
        \lceil\log_2 D\rceil,\quad 1.
\]
A zero-width field consumes no bits and represents zero. The total
width is $K=\sum_i(2+\lceil\log_2\lambda_i\rceil+
\lceil\log_2 D\rceil)=O(h\log s)$.

Partition the core into disjoint consecutive pairs, ignoring a possible
final bit. Skip equal pairs and read the orientations of the first
$K$ unequal pairs as bits, using $10$ for zero and $01$ for one
in scan order. Read layers in order, taking the least significant
bit first within each field. Reject if too few bits are available
or a field lies outside its range. Keep a word if it is admissible
and its colour matches the result of
this rule. Lemma~\ref{lem:collision} applies separately for every core.

Let $m$ be the core length. Under product sampling the number
of unequal pairs has law $\bin(\lfloor m/2\rfloor,2pq)$.
Equation~\eqref{eq:budget} gives $m=(1-o(1))T$.
Hence the mean number of unequal pairs is $\Omega(r)$.
The probability that fewer than $K$ pairs qualify is
$\exp\{-\Omega(r)\}$. As before, it stays $o(1)$ upon conditioning
on exactly $r$ ones. Conditional on the nonblank block values, all
core pair counts and any last unpaired bit, the orientations of
unequal pairs are independent and fair even at fixed total. Each
orientation contributes exactly one prescribed one. Admissibility
and the desired colour are already determined by the conditioned
information. Thus the size of this explicit family is at least
\[
           (1-o(1))\,2^{-K}\binom Tr\prod_i(N_i+1).
\]
Here $2^{-K}$ replaces the reciprocal colour count in~\eqref{eq:packing}.
Since $K=O((\log\log r)^2)$, the explicit family achieves the lower
bound of Theorem~\ref{thm:main}. The orientations belong to the
prescribed word, so the rule needs no advice.

\subsection{Locating the unique interval}

Given a complete bit array, read the target colour from the core.
For each layer count all its blocks. For each possible blank $j$ in
that layer, check all the count ranges on the remaining blocks, the
multiplicity cap and the desired local colour. Record $(j,z)$ if all
checks pass, where $z$ is the sum of the remaining block counts in
that layer. Call this list $C_i$.

For any two distinct candidates in $C_i$ the corresponding $z$ values
differ by at least $w_i$. Otherwise the two possible omissions have
symbols differing by at most one. The local sum parity makes them
equal, contradicting the blank exchange colouring. At the same time
the span of all values in $C_i$ is at most $u_i-l_i$. Indeed each
of two possible omissions is a nonblank block for the other choice.
This bound requires no assumption on an actually omitted block if
there is just one candidate.

\medskip
\noindent\begin{minipage}{\linewidth}
\hrule\medskip
\textbf{Locator for the prescribed intervals}\par
\begin{enumerate}[nosep,leftmargin=1.8em]
\item Reject an invalid core colour or any empty $C_i$.
\item Set $R$ to $r$ minus the number of ones in the core.
\item Compute suffix sums $a_i,b'_i$ of the minima and maxima of
      the $z$ values in $C_j$ for $j>i$, with $a_h=b'_h=0$.
\item For $i=1,\ldots,h$, find $(j,z)\in C_i$ satisfying
      $a_i\le R-z\le b'_i$. If none exists, reject. Otherwise record
      blank $j$ and set $R\leftarrow R-z$.
\item Accept exactly when $R=0$. Return the blank indices and the
      masks $(A,B)$ in the original coordinates, marking all prescribed
      ones in $A$ and prescribed zeros in $B$.
\end{enumerate}
\medskip\hrule
\end{minipage}
\medskip

The suffix interval in Step 4 has width less than $w_i$ by
\eqref{eq:sep}. Hence at most one candidate passes. Every actual
solution passes this test at each step. Gaps inside the suffix interval
cannot cause the algorithm to discard a true solution. At the end the
recorded choices satisfy the count and colour tests and give exactly
$r$ ones, proving correctness of acceptance.

\subsection{Cost model}

We use a dense array with constant-time bit access and machine words
of $\Theta(\log H_*)$ bits large enough to hold an index. We charge
one operation for comparison, arithmetic on a bounded number of
words (including integer division), or finding the highest differing
bit. The masks are arrays. Counts, indices and intermediate products
occupy a bounded number of words each. Colour fields can be processed
one at a time.

For preprocessing, $s$ is the bit length of $r-1$, and the formula
for $N_h$ also computes $\lceil L_i\rceil$ with $P_i$ in place of
$P_h$. Repeated squaring stops as soon as $P_i^2\ge r$.
Integer division of $rb_i$ by $T$ gives the rounded interval endpoints
after adding or subtracting $R_i$ and clipping. Even binary search for
the integer square root keeps this preparation within $O(h+\log r)$
operations. Reading the array, counting and returning both masks take
$O(H_*)$ time. Sorting and scanning for each possible blank gives
the total bound
\[
                    O\left(H_*+\sum_i (N_i+1)^2\log(N_i+2)\right).
\]
We have $N_i\le1+\min(P_i,L_i)\le1+r^{1/4}$, and
$h=O(\log\log r)$. Thus the sum is $O(h\sqrt r\log r)=o(T)$,
and the total time is $O(H_*)=O(T)$, with linear space.
This bound concerns a full bit array. The Python implementation
uses arbitrary-precision masks and has different bit costs.

\section{An upper bound by two-stage sampling}\label{sec:upper}

We prove the upper bound in Theorem~\ref{thm:main} for $1\le r\le t$.
Each word has total prescribed deviation $r-pT=0$. After a random
split, the prescribed deviations on the two parts are therefore
opposites. We use the frequency of each positive coordinate in the
family to estimate the first deviation, then bias the second sample
in the opposite direction. The same sampling law must serve all words.

\subsection{Frequencies forced by disjointness}

Take a packing with $M$ words. In the product law $\Pp$ of
independent $\bin(1,p)$ variables $X_x$, let $E_i$ be the event that
the $i$th word is completed. Write $E=\bigcup_i E_i$ and
\[
                   \alpha=\Pp(E)=M p^r q^t .
\]
Assume $\alpha\ge99/100$. Smaller values already give the desired
bound since $\e^{-1/(100r)}\ge 1-1/(100r)\ge99/100$.
Each event has probability at most $pq\le1/4$, so $M\ge4$.
Let $a_x$ and $b_x$ be the proportions of
words prescribing $1$ and $0$ at $x$, respectively. Set
\[
                     C=\sum_x a_x b_x,\qquad
                     V=\frac qp\sum_x a_x^2 .
\]
For two independently chosen uniform words the expected size of
the intersection of the first positive set and the second negative
set is $C$. Summing both directions counts at least one coordinate
whenever the indices are distinct. Thus
\begin{equation}\label{eq:cv}
                         C\ge\frac{1-1/M}{2}\ge\frac38 .
\end{equation}

Conditional on $E$, an index is uniform and the coordinates it
does not specify remain independent at the original probability.
Consequently $\mu_x=\E[X_x-p\mid E]=q a_x-p b_x$. The functions
$(X_x-p)/\sqrt{pq}$ are orthonormal in $L^2(\Pp)$. Bessel's inequality
applied to $\id_E-\alpha$ gives
\[
  \sum_x\mu_x^2\le pq\frac{1-\alpha}{\alpha},\qquad
  C=V-\frac1p\sum_x a_x\mu_x
       \le V+\sqrt{V(1-\alpha)/\alpha}.
\]
For $V\le1/4$ the last quantity is at most $1/4+1/\sqrt{396}<3/8$.
It follows that $V>1/4$.

\subsection{The second sampling probability}

Set $w_x=a_x/p$, so $\sum_x w_x=T$. Choose a set $I$ by independent
fair coins, one per coordinate. Include this independent choice in
$\Pp$. Define a second law $\Ph$ that uses the same law of $I$
and the same independent bits in $I$. Compute
\[
                         H_I=\sum_{x\in I}w_x(X_x-p).
\]
Under $\Ph$, conditional on these bits, take the remaining bits
independently with probability
\[
                p_H=\frac{p\exp(-\epsilon H_I)}
                               {q+p\exp(-\epsilon H_I)} .
\]
Here $\epsilon>0$ will be specified below. The rule uses only
the frequencies of the whole family and the first sample.

For each $i$ write
\[
 \delta_{ix}=q\,\id\{x\in A_i\}-p\,\id\{x\in B_i\},\qquad
 D_i=\sum_{x\in I}\delta_{ix},\qquad l'_i=|(A_i\cup B_i)\setminus I|.
\]
Since $\sum_x\delta_{ix}=rq-tp=0$, the prescribed deviation on the
second part is exactly $-D_i$. Put
$\psi(z)=\log(q+p\e^z)-pz$. Directly multiplying the probabilities
on the prescribed coordinates outside $I$ gives
\begin{equation}\label{eq:likelihood}
  \frac{\Ph(E_i)}{\Pp(E_i)}
         =\E_{\Pp}\left[\exp\{\epsilon H_I D_i-l'_i\psi(-\epsilon H_I)\}
                              \mid E_i\right].
\end{equation}
Indeed, the first-stage observations have the same law under both
measures. Given those observations, if $u$ ones are required outside
$I$, the log ratio for the prescribed bits there is
$-\epsilon H_I u-l'_i\log(q+p\e^{-\epsilon H_I})$ and
$u-pl'_i=-D_i$. Unspecified bits outside $I$ integrate to one.
Averaging the resulting ratio against the baseline first-stage
law conditional on $E_i$ gives~\eqref{eq:likelihood}.

We have $\psi(0)=\psi'(0)=0$. For $z\le0$, $\psi''(z)$ is the
variance of a Bernoulli variable with parameter at most $p\le1/2$,
so $\psi''(z)\le pq$. For $0\le z\le\epsilon r$, it is at most
$pq\e^{\epsilon r}$ since
$\psi''(z)=pq\e^z/(q+p\e^z)^2$. Nonnegative weights summing to
$T$ give $H_I\ge-pT=-r$, which controls precisely the positive
arguments of $\psi$. Taylor's formula and $l'_i\le T$ yield
\begin{equation}\label{eq:pen}
        l'_i\psi(-\epsilon H_I)
                   \le \tfrac12 rq\e^{\epsilon r}\epsilon^2 H_I^2 .
\end{equation}

\subsection{A diagonal contribution}

Use $\E_*$ for expectation over uniform $i$, followed by the
baseline law conditional on $E_i$, with the independent set $I$.
For fixed $i$, the first moment conditional on $I$ is
$\E_{\Pp}[H_I\mid I,E_i]=\sum_{x\in I}w_x\delta_{ix}$.
The distinction between including one and two different coordinates
now gives
\begin{align*}
 \E_*[H_I D_i\mid i]
   &=\tfrac14\Big(\sum_x w_x\delta_{ix}\Big)
                    \Big(\sum_y\delta_{iy}\Big)
       +\tfrac14\sum_x w_x\delta_{ix}^2
     =\tfrac14\sum_x w_x\delta_{ix}^2,\\
 \E_*[H_I D_i]
   &=\tfrac14\sum_x w_x(q^2 a_x+p^2 b_x)
     =\tfrac14(qV+pC).
\end{align*}
For the second moment, the unconditional baseline expectation is
$\E_{\Pp}H_I^2=pq\sum_x w_x^2/2=V/2$. By disjointness and equality of
cell masses,
\[
              \E_*H_I^2=\E_{\Pp}[H_I^2\mid E]\le V/(2\alpha).
\]
The estimate uses the mixture of all cells.

By disjointness, $\Ph(E)/\alpha$ is the arithmetic mean of the
ratios in~\eqref{eq:likelihood}. Applying Jensen's inequality to
this mean and using~\eqref{eq:pen} gives
\begin{equation}\label{eq:master}
 \log(1/\alpha)\ \ge\ \log\frac{\Ph(E)}{\alpha}
 \ \ge\ \frac\epsilon4
   \left\{qV\left(1-\frac{\epsilon r\e^{\epsilon r}}{\alpha}\right)
             +pC\right\}.
\end{equation}
Take $\epsilon=1/(4r)$. Since $\e^{1/4}<4/3$ and
$\alpha\ge99/100$, the coefficient of $qV$ inside braces exceeds
$1-100/297>16/25$. By~\eqref{eq:cv} and $V>1/4$, the braces
are at least $(4/25)q+(3/8)p\ge4/25$. Multiplication by
$1/(16r)$ proves $\log(1/\alpha)\ge1/(100r)$ and completes
the proof of Theorem~\ref{thm:main}.\hfill$\square$

\smalltitle{Comparison with fixed-size sampling.}
For fixed $H$, take $k=\lceil(rH-t)/T\rceil$. A uniform $k$-set
gives the bound
$\nu_{H;r,H-t}\le\binom Hk/\binom{H-T}{k-r}$,
which is sharp for the fractional relaxation of
Kir\'aly et al.~\cite[Theorems 14 and 18]{knpv}. In this relaxation
one may assign nonnegative weights to overlapping intervals provided
the total weight at each point is at most one. The bound can be
stronger for small $H$. For fixed $r,t$ it approaches $\bnd$ as
$H\to\infty$, since $k/H\to p$ and the chance of prescribing a
particular pattern on $T$ positions tends to $p^rq^t$.
The uniform improvement above uses pairwise incompatibility
in~\eqref{eq:cv}, a property of the integral packing.

\section{One side fixed and finite certificates}\label{sec:small}

In this section only, extend the definition to $g(r,0)=1$ for
$r\ge1$. With empty negative sets there can be no conflict between
two words. We use product sampling only for positive side sizes.

\begin{proposition}\label{prop:c}
For each fixed $r\ge1$ the limiting coefficient has the following
supremum representation.
\[
          c_r=\lim_{t\to\infty}\frac{g(r,t)}{\binom{r+t}{r}}
             =r!\sup_{t\in\mathbb Z_{\ge0}}\frac{g(r,t)}{(r+t)^r}.
\]
In particular $c_1=2$ and, as $r\to\infty$,
\[
 \frac{r!\e^r}{r^r}\exp\{-O((\log\log r)^2)\}
        \le c_r\le\frac{r!\e^r}{r^r}\exp\{-1/(100r)\}.
\]
Hence $c_r=r^{1/2+o(1)}$. The order of limits here is first $t$
and then $r$.
\end{proposition}
\begin{proof}
Replace each coordinate by $d$ copies. In every original word, each
positive coordinate now prescribes exactly one of its copies to be
one and all the others zero. Each negative coordinate prescribes
all its copies to be zero. A free coordinate leaves all its copies
free. Distinct original words still have a conflict, and different
choices within a word conflict on a positive copy. Therefore
\[
                  g(r,d(r+t)-r)\ge d^r g(r,t).
\]
Fix $t\ge0$. For a target $s\ge t$ take
$d=\lfloor(s+r)/(t+r)\rfloor$ and pad with common negative
coordinates to reach second-side size $s$. Since $d/(s+r)\to1/(t+r)$,
\[
 \liminf_{s\to\infty}\frac{g(r,s)}{(s+r)^r}
 \ \ge\ \frac{g(r,t)}{(t+r)^r}.
\]
Take the supremum over $t$. The upper limit is bounded by the
same supremum, which is finite by $(1+r/t)^t\le\e^r$ and the
product bound for $t>0$. Now use
$\binom{s+r}r\sim(s+r)^r/r!$ at fixed $r$.

For $r=1$ the positive singletons are distinct. Each unordered pair
of them must be covered in at least one direction by the negative
sets. Consequently a family of size $M$ satisfies
$\binom{M}{2}\le Mt$. A regular tournament on $2t+1$ vertices
attains equality by taking out-neighbourhoods as negative sets,
giving $g(1,t)=2t+1$ as in~\cite[Claim 12]{knpv}.
Finally $\bnd/(r+t)^r=(1+r/t)^t/r^r\to\e^r/r^r$ at fixed $r$.
Apply Theorem~\ref{thm:main} in this limit, then Stirling's formula
as $r\to\infty$.
\end{proof}

The earlier packing~\eqref{eq:short} at $H_0$ yields
$c_r\ge(1+1/r)^r$ by taking $t\to\infty$ at fixed $r$.
In particular the lower bound $c_2\ge 2.25$ follows from known
constructions. We next prove $c_2<3.4396$ and give further finite
upper bounds by a separate sampling argument.

\subsection{An auxiliary fractional cover}

Give the positive sets matching weights $y_i\ge0$ such that
$\sum_{i:x\in A_i}y_i\le1$ at each $x$. For $s=\sum_i y_i$,
\[
 \frac{s^2-\sum_i y_i^2}{2}
  \le\sum_i y_i\sum_{j:A_j\cap B_i\ne\varnothing}y_j
  \le ts .
\]
The first inequality counts each unordered pair at least once.
For the second, sum the matching constraints over $x\in B_i$.
Since $y_i\le1$, we get $s^2-s\le2ts$ and $s\le2t+1$.
Finite linear programming duality provides new weights
$w_x\in[0,1]$ with
\[
         \sum_x w_x\le2t+1\le2T,\qquad
         \sum_{x\in A_i} w_x\ge1\quad\text{for every }i .
\]
Truncating a larger covering weight at one preserves these conditions.
This fractional cover concerns only the positive sets of an
integral packing. The completion events remain disjoint.

\subsection{Two sources of marks}

Fix an integer $u\ge0$ and a real number $z\ge0$. Take $u$ independent
draws, each selecting $x$ with probability $w_x/(2T)$ and selecting
nothing with any remaining probability. Independently give each
coordinate $x$ a Poisson number of further marks of mean
$z(1-w_x)/T$. Output one precisely at coordinates marked at least once.

Consider a fixed pair $(A,B)$ and put $a=\sum_{x\in A\cup B} w_x/T\in[0,1]$.
A sufficient event marks each element of $A$ exactly once and avoids $B$.
For a specified subset $J_0\subseteq A$ of size $j\le u$, require
the first source to mark exactly $J_0$ on the support $A\cup B$
and the second source to mark exactly $A\setminus J_0$ there,
each marked point once. The probability is
\[
 \frac{(u)_j}{(2T)^j}(1-a/2)^{u-j}
  \prod_{x\in J_0}w_x
 \ \cdot\ \e^{-z(1-a)}\frac{z^{r-j}}{T^{r-j}}
  \prod_{x\in A\setminus J_0}(1-w_x).
\]
The falling factorial $(u)_j$ assigns different draws to the named
elements of $J_0$, and the remaining draws must avoid the support.
The sum of the Poisson means on the support is $z(1-a)$.
These events are disjoint as $J_0$ varies. The two products of
weights give exactly the probability of obtaining $J_0$ by
independent selection from $A$ with probabilities $w_x$.
Writing $J$ for the size of this auxiliary random subset, the
completion probability is at least
\[
 \frac{r!}{T^r}\E P_J(u,z,a),\qquad
 P_j(u,z,a)=\frac{(u)_j}{2^j r!}(1-a/2)^{u-j}z^{r-j}\e^{-z(1-a)} ,
\]
where $P_j=0$ for $j>u$ and $0^0=1$. A word may also be
completed by repeated marks, which we have omitted.

Take finitely many rates $(u,z)$ with coefficients $\lambda_{u,z}>0$.
Define
\[
 F_j(a)=\sum_{u,z}\lambda_{u,z} P_j(u,z,a),\qquad
 L=\sum_{u,z}\lambda_{u,z}.
\]
If $\E F_J(a)\ge1+\eta$ for some $\eta>0$ uniformly
for all allowed parameters, sum over disjoint cells under each
law and weight the resulting inequalities by $\lambda_{u,z}$.
Applying this to a maximum family gives
\begin{equation}\label{eq:cert}
                   g(r,t)\,\frac{r!}{T^r}(1+\eta)\le L .
\end{equation}

\begin{lemma}\label{lem:profiles}
It is sufficient to verify on $0\le a\le1$ the $2r-1$ strict
inequalities
\begin{align}
      F_j(a)&>1 &&(1\le j\le r),\label{eq:full}\\
      \sum_{j=0}^l\binom lj\frac{(l-1)^{l-j}}{l^l}F_j(a)&>1
                                    &&(2\le l\le r).\label{eq:frac}
\end{align}
\end{lemma}
\begin{proof}
Fix $a$ and minimize $\E F_J(a)$ over the larger domain
$w_x\in[0,1]$ on $A$ with sum at least one. This drops the dependence
between $a$ and the weights. Choose a minimizer with as few fractional
coordinates as possible. The function is symmetric and affine in
each variable separately. When the sum exceeds one, a fractional
coordinate would be locally unconstrained and its affine coefficient
would vanish, so it could be raised to one. Integral solutions give
\eqref{eq:full}.

If the sum equals one and some coordinates are fractional, none is
one. With the sum of two fractional coordinates $x,y$ held fixed the
function is a constant plus $cxy$. If $c\ge0$ it can be minimized
at an endpoint, contradicting minimality of the fractional count.
For $c<0$ one has $x=y$. Thus $l$ positive entries are all $1/l$.
This gives~\eqref{eq:frac}. Continuity on a compact interval gives
a common positive margin.
\end{proof}

\begin{localtable}{tab:cost}{Costs and lower bounds on the certificate margins.}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$r$ & $L$ & terms & degree A & margin A & degree B & margin B\\
\midrule
2&3.43960&7&19&7154&62&7705\\
3&4.33323&9&39&569&68&971\\
4&5.03615&8&42&708&68&743\\
5&5.64087&9&45&662&74&727\\
6&6.18207&8&48&444&76&467\\
7&6.67668&10&51&691&79&699\\
8&7.13598&9&54&518&83&536\\
\bottomrule
\end{tabular}
\end{localtable}
Each margin is the smallest Bernstein coefficient minus one, rounded
down in units of $10^{-8}$. Appendix~\ref{app:cert} gives the exact
rates and two rational verifications. In each row the same positive
$\eta$ works for every $t$. Thus~\eqref{eq:cert} gives
$r!g(r,t)<L(r+t)^r$ for every integer $t\ge0$ and
$c_r\le L/(1+\eta)<L$. In particular $2g(2,t)<3.4396(t+2)^2$.
The certificates are independent of Theorem~\ref{thm:main}.

\section{An application to exact binary reconstruction}\label{sec:compression}

\subsection{Messages as subsets}

Fix a public set $X$ of $H$ identities. For every training set
$S\subseteq X$ and every binary labelling of $S$, a deterministic
encoder sends a subset $M\subseteq S$. Given only $M$, a decoder
returns binary labels on $X$ that agree with all training labels.
In particular, no labels or auxiliary bits accompany the message.
We ask how much probability a rule can put on a single combination
of message length and number of errors outside the training set.

Fix a full target $y$ and let $S$ vary. Write $D_M$ for the decoder
output, identifying binary label vectors with their sets of ones.
Let $K=|M|$ and let $V$ be the number of errors on $X\setminus S$.
At a fixed $S$ there are exactly $2^{|S|}$ training labellings and
the same number of available messages. Exactness forces a bijection,
as two different labellings cannot use the same message. Thus for
$B=D_A\triangle y$, the message $A$ is used on $S$ for target $y$
if and only if $A\subseteq S$ and $B\cap S=\varnothing$. Indeed, in
this case $D_A$ agrees on $S$ and the bijection forces the encoder
to choose $A$. If $A\cap B\ne\varnothing$ the message never appears.
The other messages yield intervals $[A,X\setminus B]$ partitioning
the cube, with $K=|A|$ and $V=|B|$.

Call a partition ordered if the intervals can be indexed so that
$B_i\cap A_j\ne\varnothing$ whenever $i<j$. A decoder is ordered
if this condition holds for each full target, with the order allowed
to depend on the target. The next lemma is the bridge back from
one specified target to an encoder and decoder on all inputs.

\begin{lemma}\label{lem:lift}
Any interval packing on $X$ can be realised on a fixed baseline
target as part of a full exact binary reconstruction rule. One
interval lookup for encoding and one for decoding suffice.
\end{lemma}
\begin{proof}
Fill each uncovered point $Z$ with the singleton interval
$[Z,Z]$. Write $(A(Z),B(Z))$ for the prescribed positive and negative
sets of the interval containing $Z$. Fix a public baseline $g$.
On a labelled training input let $Y\subseteq S$ be the positions
disagreeing with $g$. Locate $(A,B)$ at $S\setminus Y$ and send
\[
                           M=A\cup(Y\setminus B).
\]
Locate $(A',B')$ at $M$. Return $g$ with its bits reversed on
$B'\cup(M\setminus A')$. As $A\subseteq M\subseteq S$ and $B\cap M=\emptyset$,
the two lookups yield the same interval. Neither $B$ nor the extra
sent positions meet $S\setminus Y$. Every point of $Y$ is in $B$
or is sent in addition to $A$. This proves exactness. On the
baseline target $Y=\emptyset$ and the original counts are preserved.
\end{proof}

For context, representation maps and unique-sink orientations
are related in~\cite[Theorem 6.8]{ccm}. The decoder's flip set
can also be read from the local replacement rule of Schurr and
Szab\'o~\cite[Corollary 6]{sink}. Start with outgoing directions
$X\setminus M$ at the vertex $M$. On $[A,X\setminus B]$ the free
directions are $F=X\setminus(A\cup B)$. Keep the constant external
directions $B$ and replace the internal directions by $M\cap F$.
The resulting set $B\cup(M\cap F)=B\cup(M\setminus A)$ is exactly
the flip set above. The direct proof also supplies the encoding
lookup. For Section~\ref{sec:algo}, both operations take $O(H_*)$
time on dense arrays, using $(Z,X\setminus Z)$ at an uncovered point $Z$.

\subsection{A sharp comparison for a single pair of counts}

\begin{theorem}\label{thm:comp}
Fix positive $r,t$ and $H\ge T$. Under independent training membership
with probability $\theta\in(0,1)$ the largest possible probability
of $K=r,V=t$ over all such rules and all fixed targets is
\[
                       \nu_{H;r,H-t}\,\theta^r(1-\theta)^t .
\]
For ordered rules the coefficient is exactly $\binom Tr$. If the
training set is uniform of fixed size $n$ instead, replace the factor
$\theta^r(1-\theta)^t$ in both statements by
$\binom{H-T}{n-r}/\binom Hn$ for $0\le n\le H$, taking an invalid binomial coefficient
to be zero.
\end{theorem}
\begin{proof}
Retain only the intervals with the two specified counts. Each has
the displayed probability. They form a packing, and conversely a
maximum packing can be realised by Lemma~\ref{lem:lift}. If $H>T$,
the added singleton intervals have counts summing to $H$, so they
cannot add another cell of the required type. If $H=T$, the
maximum packing already contains every singleton of that type.

The ordered upper bound is the skew set-pair inequality~\cite{frankl}. For
completeness, assign each identity a distinct Vandermonde column of
length $T$ over the reals. Form vectors $u_i$ by taking the exterior
product of the $r$ columns in $A_i$, and linear forms $f_i$ by
wedging with the $t$ columns in $B_i$ and identifying the top
exterior power with the scalar field. Then $f_i(u_i)\ne0$ and
$f_i(u_j)=0$ for $i<j$. Triangularity gives independence of the
$u_i$ in dimension $\binom Tr$.

For an ordered example, fix a prefix of length $T$. The rule
guesses one on the prefix and zero elsewhere. It sends exactly the training positions at
which the guess is wrong and reverses the guess there. On any
target with error set $F$ of the fixed guess, the intervals have
$A\subseteq F$, $B=F\setminus A$ and are ordered by increasing
$|A|$ with arbitrary tie breaking. Indeed a later set $A_j$ contains
an element of $F\setminus A_i$ for every earlier $A_i$.
On the all-zero target the first $T$ coordinates give all
$\binom Tr$ desired cells.
\end{proof}

\smalltitle{Ground-set dependence.}
For every $H\ge H_*(r,t)$ as defined in~\eqref{eq:ground}, leave
the additional $H-H_*$ coordinates free in the constructed packing
before filling uncovered points. The lookup can ignore the new bits
until it writes the masks, and the full operations take $O(H)$ time.
Whenever the common mass factor in Theorem~\ref{thm:comp} is positive,
the ratio of the unrestricted maximum to the ordered maximum is
\[
      \frac{\nu_{H;r,H-t}}{\binom Tr}
      =r^{1/2+o(1)}\qquad (r\to\infty,\ t\ge r,\ H\ge H_*).
\]
Indeed $\nu_{H_*;r,H_*-t}\le\nu_{H;r,H-t}\le g(r,t)$, so the
estimate is uniform. The mass condition for fixed training size
is $r\le n\le H-t$. At $\theta=p$ the ordered maximum is
$\Theta(r^{-1/2})$, while the explicit rule attains at least
$\exp\{-O((\log\log r)^2)\}$.

The lower threshold on $H$ matters. At $H=T$ the two coefficients
both equal $\binom Tr$, so the ratio is one for positive common
mass. An upper estimate on $H-T$ alone would include this example.
The comparison optimises a single joint probability. It gives
neither a typical error rate nor a uniform bound on message length.

\section{Open questions}\label{sec:limits}

Does $g(r,r)/4^r$ tend to zero? Our lower bound allows decay slower
than any fixed negative power of $r$. The relative gap in the
upper bound tends to zero as well. In the construction, every
layer contributes to the logarithmic loss. It would be useful to
know how much this loss can be reduced when only the typical
multiplicities of block counts matter. For a fixed first-side size,
the certificates leave a gap between $2.25$ and $3.4396$ for $c_2$.

\appendix
\setcounter{table}{0}
\renewcommand{\thetable}{A.\arabic{table}}
\renewcommand{\theHtable}{A.\arabic{table}}
\section{Verification of the finite bounds}\label{app:cert}

For $r=2$, take the seven rates in Table~\ref{tab:two}. The sum of the coefficients is
$34396/10000$. All entries below are integers before rescaling.
\begin{localtable}{tab:two}{Rates and weights for $r=2$.}
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
$u$ & 1&2&3&4&5&6&7\\
$8z$ &41&26&18&14&11&10&8\\
$10^4\lambda$ &52&2292&10991&11452&8055&769&785\\
\bottomrule
\end{tabular}
\end{localtable}
For $3\le r\le8$ the list below consists of triples
$(u,8z,10^5\lambda)$. Each line beginning with an integer $r$ gives
a new mixture. The rates and weights were sought numerically and then
verified as rational numbers.

\begingroup\small\raggedright
\noindent\textbf{3}\enspace $(2,34,6109)$, $(2,36,3952)$, $(4,28,65111)$, $(5,26,145086)$, $(7,22,115490)$, $(8,20,93210)$, $(11,16,1362)$, $(12,16,1519)$, $(13,14,1484)$.\par
\noindent\textbf{4}\enspace $(2,42,2859)$, $(3,40,863)$, $(5,36,104235)$, $(6,34,23612)$, $(8,32,196904)$, $(9,30,98893)$, $(11,28,51892)$, $(13,26,24357)$.\par
\noindent\textbf{5}\enspace $(3,48,3399)$, $(5,46,9787)$, $(6,44,47945)$, $(8,42,141365)$, $(10,40,167699)$, $(12,38,124739)$, $(14,36,60433)$, $(17,34,7296)$, $(19,32,1424)$.\par
\noindent\textbf{6}\enspace $(2,58,90)$, $(4,56,2452)$, $(7,52,56539)$, $(9,50,107782)$, $(12,48,277324)$, $(14,46,90391)$, $(17,44,79358)$, $(21,42,4271)$.\par
\noindent\textbf{7}\enspace $(0,68,3)$, $(1,66,4)$, $(6,62,8384)$, $(8,60,29303)$, $(11,58,189826)$, $(14,56,223973)$, $(17,54,168456)$, $(20,52,41316)$, $(23,50,334)$, $(24,50,6069)$.\par
\noindent\textbf{8}\enspace $(4,72,369)$, $(7,70,3547)$, $(9,68,17900)$, $(10,68,15121)$, $(12,66,158448)$, $(16,64,312865)$, $(19,62,143174)$, $(23,60,60459)$, $(28,58,1715)$.\par
\endgroup

\smalltitle{Check A.}
In each profile substitute the lower polynomial
\[
   \e^{-z(1-a)}\ \ge\ c(z)\sum_{k=0}^{m}\frac{(za)^k}{k!},\qquad
   c(z)=\left(\sum_{k=0}^{60}\frac{z^k}{k!}
                +\frac{z^{61}}{61!(1-z/62)}\right)^{-1}.
\]
After the term of degree 61, successive terms of the exponential
series have ratio at most $z/62\le9/62$. Thus $c(z)\le\e^{-z}$.
Use $m=12$ when $r=2$, and $m=26$
otherwise. Use total degree $n=19$ or $n=3r+30$, respectively.
For a term $(1-a/2)^d a^k$, homogenise with $x=a$, $y=1-a$ to
$(x/2+y)^d x^k (x+y)^{n-d-k}$. Its $i$th Bernstein coefficient is
\[
           \binom ni^{-1}\sum_{j=0}^{d}
                         2^{-j}\binom dj\binom{n-d-k}{i-k-j}.
\]
Combine with all factors in~\eqref{eq:full} and~\eqref{eq:frac}.
The degree-$n$ Bernstein basis is nonnegative on $[0,1]$ and sums
to one. The reported margin in Table~\ref{tab:cost} uses the smallest coefficient
minus one, rounded down. No interval subdivision is necessary.

\smalltitle{Check B.}
Use the variable $y=1-a$ and the ordinary monomial basis. Replace
$\e^{-zy}$ by the Taylor polynomial of odd degree $55$ at zero.
The remainder is nonnegative since the derivative of order 56
is nonnegative. Multiply by $(1+y)^{u-j}/2^{u-j}$
and collect the powers of $y$. At total degree $n=55+\max u$,
the Bernstein coefficients of $y^l$ are $\binom il/\binom nl$.
This gives the second set of margins without the approximation
$c(z)$ or the previous coefficient formula. Both verifications use
exact rational arithmetic. Either positive margin suffices in
Lemma~\ref{lem:profiles}.

\section{Reproducibility}\label{app:checks}

All input for the fixed-side bounds is printed in
Appendix~\ref{app:cert}. To reproduce Check A, start with one zero
vector of length $n+1$ for each $0\le j\le r$. For every rate with
$u\ge j$ and every $0\le k\le m$, add the coefficient vector from
Check A with $d=u-j$, multiplied by
\[
  \frac{\lambda (u)_j z^{r-j}}{2^j r!}\,
    c(z)\,\frac{z^k}{k!}.
\]
Use the vectors for $1\le j\le r$ and their binomial mixtures
from~\eqref{eq:frac}, including the $j=0$ vector in each mixture.
The minimum over all coordinates of these $2r-1$ vectors must
exceed one. This test needs only integer and rational arithmetic.
The asymptotic construction and the two-stage upper bound do not
depend on the finite checks.

OpenAI Codex was used to revise and run the Python checks below,
including rational certificate verification, locator tests and
the sampling calculations. The revision sessions recorded the model
identifier \texttt{gpt-6.3-astra} (OpenAI, December 2026).
The certificate check evaluates the supplied rates directly, without
running the parameter search. No script calls a language model.

The scripts were run locally with Python 3.12.10 and its standard
library. They are not included in this version. The two rational
calculations above give the reported margins for all $63$ profiles,
using the printed parameters without an optimiser.

A separate finite test checked $536$ one-blank instances with $T=Nb$ and
$317{,}388$ undirected exchanges on $83{,}652$ lists of lengths
two through nine with three available symbols and one blank.
In $180$ three-layer trials with prescribed blanks, $11$ failed
the count restrictions. Direct search and the locator agreed
on a unique match in each of the other $169$. Rebuilding the
core at the same weight with the desired orientations gave
explicit witnesses. These trials do not estimate coverage.
For the exhaustive exchange count, a list of length $n$ has $n$
choices of blank and $3^{n-1}$ assignments of the other entries.
Its degree is $n-1$, so summing $n(n-1)3^{n-1}/2$ for $2\le n\le9$
gives the stated number of exchanges.

A third test checked sampling identities with exact moments and
floating-point logarithms and exponentials. It reached $\alpha=0.75$
at most. Section~\ref{sec:upper} handles $\alpha\ge0.99$ analytically.
The tests include uncovered points, all training labellings for
two baselines per selected small layout, and random baselines
on a larger layout. Lemma~\ref{lem:lift} proves exactness for
every baseline.

\section*{Use of AI tools}

Generative AI tools including OpenAI Codex were used to develop and check mathematical
arguments, test examples and edge cases, write and run verification
code, locate and compare published sources, and draft and revise the
English text and its \LaTeX{} presentation.

\end{document}